\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.05in,right=1.05in,top=1.01in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor,fancyhdr}
\usepackage[protrusion=true,expansion=false]{microtype}
\definecolor{ink}{RGB}{21,49,72}
\definecolor{link}{RGB}{6,89,100}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
pdftitle={Rank Lower Bounds for Mixed-Characteristic XOR Representations and Depth-Two Modulo-Six Circuits},
pdfauthor={Xidan Song},pdfsubject={Computational complexity, modular circuits},
pdfkeywords={modular circuits, XOR, Walsh characters, rank, 10.5281/zenodo.25746665}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}
\newcommand{\Mod}{\mathrm{MOD}}
\newcommand{\supp}{\mathrm{supp}}

\newcommand{\rank}{\operatorname{rank}}

\title{Rank Lower Bounds for Mixed-Characteristic XOR Representations and Depth-Two Modulo-Six Circuits}
\author{Xidan Song}
\date{29 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Rank Lower Bounds for Mixed-Characteristic XOR\\[3pt]
Representations and Depth-Two Modulo-Six Circuits\par}
\vspace{9pt}
{\large Xidan Song\par}
\vspace{3pt}
School of Computer Science, Wuhan University\\
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}\quad
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}\\[5pt]
{\small 29 December 2026\quad$\cdot$\quad
\href{https://doi.org/10.5281/zenodo.25746665}{doi.org/10.5281/zenodo.25746665}}
\end{center}

\begin{abstract}
Let $a$ be a bit represented by $s_2$ weighted cube-root characters over the field of four elements, and let $P$ be a sum of $s_3$ weighted sign characters over the field of three elements. Suppose the XOR of $a$ and $P^2$ is a nonconstant test of Hamming weight modulo a fixed integer $d$ coprime to six. On every sufficiently large cut with side lengths $m,l$, the binary rank of $a$ and the ternary rank of $P$ are both $\Omega_d(ml/(\log(2+s_2)\log(2+s_3)))$. This holds after imposing a small linear number of binary and ternary equations on each side, provided both fibers are nonempty, and extends to nontrivial linear combinations of control slices. The proof combines exclusion of short column sums with simultaneous $p$-adic interpolation. For depth-two modulo-six circuits with arbitrary accepting sets we obtain $\Omega_d(n^2/\log^2 n)$ bottom gates and $\Omega_d(n^3/\log^2 n)$ input wires. We also prove exponential size under a local covering hypothesis on the active parity labels, allowing pair sums from a set of quadratic evaluation rank $O(n)$. A Lean formalization proves the unconditional gate and wire bounds for the indicator of weight zero modulo five. The unrestricted superpolynomial question remains open.
\end{abstract}
\noindent{\small\textbf{MSC 2020}\enspace 68Q17, 68Q06\quad
}

\section{Introduction}
A top gate that accepts the first three residues modulo six
already presents a difficulty for single-field arguments.
Writing $C$ for the sum entering the gate, one has
\[
  [C\bmod 6\in\{0,1,2\}]=(C\bmod 2)\oplus [(C\bmod 3)\ne1].
\]
Here $\oplus$ means addition of bits modulo two. The ternary bit
on the right is a square. Recovering its square root leaves a
choice of sign at every nonzero entry. We will force high matrix
rank for the square root itself, regardless of those choices,
provided the two expansions are short. This matters because
each bottom gate has bounded rank before the squaring step.

\subsection{The circuit problem}

Fix $d\ge2$ coprime to six and a nonconstant $R:\Z_d\to\{0,1\}$.
Write $|x|$ for Hamming weight. All logarithms are to base two
unless specified. Put $\Z_d=\Z/d\Z$. Constants $c_d,C_d$
may change between statements. Lower bounds are for sufficiently
large $n$ unless a finite range is given. A balanced cut means that
each side has at least a fixed positive fraction of the inputs.
Constants can depend on that fraction. Consider a circuit on the Boolean cube with
\begin{equation}\label{eq:main}
 C(x)=c+\sum_{j=1}^{s} T_j(w_j\cdot x\bmod 6),\qquad
 [C(x)\bmod 6\in\mathcal A]=R(|x|\bmod d).
\end{equation}
Here $c$ and the table values are integers, $w_j\in\Z_6^n$,
and $\mathcal A\subseteq\Z_6$. Offsets can be absorbed in the
tables. Each table occurrence counts once. A wire is a pair $(j,i)$ with $w_{ji}\ne0$.
Our main example is $\mathcal A=\{0,1,2\}$,
$d=5$, $R(t)=[t=0]$.

\begin{thm}[Gate and wire bounds]\label{thm:main}
Every circuit in~\eqref{eq:main} has
\[
 s=\Omega_d(n^2/\log^2 n),
 \qquad \sum_j|\supp w_j|=\Omega_d(n^3/\log^2 n).
\]
For any fixed $K$, when $s\le n^K$, each input individually
has $\Omega_{d,K}(n^2/\log^2 n)$ incident tables.
\end{thm}

\subsection{The rank theorem}
We work with two functions on a single copy of the
input. Write $a$ for a bit in $\F_2$ and $P$ for a value in
$\F_3$. Our equation is
\begin{equation}\label{eq:pair}
       h=P^2\in\{0,1\},\qquad a\oplus h=R(|x|\bmod d).
\end{equation}
Bits are identified across fields by the representatives
zero and one. For the indicated accepting interval take
$a=C\bmod 2$, $P=(C\bmod3)-1$. We treat the other accepting
sets in Section~\ref{sec:gates}.

\paragraph{List convention.}
On a Boolean cube a character is
$x\mapsto\prod_i z_i^{x_i}$. A list represents the sum of
its terms, each a scalar multiple of one character. Sign labels
belong to $\{1,-1\}$ and cube-root labels include $1$. Assume $a$ has a list of $s_2$
characters with cube-root labels and coefficients in $\F_4$,
and $P$ has a list of $s_3$ sign characters with coefficients
in $\F_3$. Write
\[
           A=\log(2+s_2),\qquad E=\log(2+s_3).
\]
In the sparse XOR problem one may always take $P=h$.
For circuits it is important that $P$ can instead be a
signed square root, so one can count tables before expanding $P^2$.

Partition the coordinates into $X,Y$ and optionally one
control $i$. Matrix rows are indexed by $x\in\F_2^X$, columns
by $y\in\F_2^Y$. With a control write $P_z(x,y)=P(x,y,z)$
and use the same notation for $a,h$. Rows and columns refer to the actual coordinates
of the two sets, with no copies or translates adjoined.
A mixed fiber is the
nonempty set of Boolean solutions of prescribed binary and
ternary linear equations, of cost the sum of the two ranks of
their coefficient matrices. We use separate fibers
$\mathcal X,\mathcal Y$ on the two sides.

\begin{thm}[Ranks on every cut]\label{thm:ranks}
Assume \eqref{eq:pair} with lists as above. Let $m=|X|$, $l=|Y|$ and $\min(m,l)\ge C_d(A+E)$.
Allow mixed fibers of cost at most $\delta_d m,\delta_d l$
respectively, with $\delta_d>0$ sufficiently small.
On $\mathcal X\times\mathcal Y$ we have
\begin{align}
 \rank_{\F_2} M_2 &\ \ge\ c_d\,ml/(AE),\label{eq:rank2}\\
 \rank_{\F_3} M_3 &\ \ge\ c_d\,ml/(AE).\label{eq:rank3}
\end{align}
Without a control take $M_2=a$, $M_3=P$. With a control take
\[
 M_2=\nu_0a_0+\nu_1a_1,\qquad M_3=\lambda_0P_0+\lambda_1P_1.
\]
Here $\nu\in\F_2^2$ and $\lambda\in\F_3^2$ are independently
chosen nonzero vectors. The bounds remain valid upon further prescribing any
one weight residue modulo $d$ on each side.
\end{thm}

For a balanced cut and polynomial list sizes the bounds are
$\Omega(n^2/\log^2 n)$. This bounds the actual rank
of $P_1-P_0$ on the specified physical cut from below.
In particular the ternary estimate applies to arbitrary
choices of the signs of the nonzero entries consistent with
the given list bound. The elementary inequality
$\rank(1+P^2)\le1+(\rank P)^2$ for the entrywise square
would lose a square root in this passage.

\paragraph{Strategy.}
Represent the columns of a rank-$r$ matrix on $r$ independent
rows. Single out one column $b$ and a family of other columns.
The XOR condition prevents short sums of the latter from
representing the corresponding multiples of $b$. Meanwhile
low-degree polynomials in lifted column entries can be interpolated
at $b$ from a prescribed weight class. Integral interpolation in
characteristic zero gives high precision for all characters of
$\F_p^r$. Lemma~\ref{lem:adic} combines these two statements.
Its two parameters multiply, yielding the bound on $r$.
\subsection{A local condition giving exponential size}
Delete one input $i$ and divide the others into sets $X,Y$
of sizes at least $\gamma n$, with $0<\gamma<1/2$ fixed. Put
$u_j=w_j\bmod 2$. A convenient sufficient condition is
that every incident gate satisfies
\[
 u_j|_X\in U+D+D+\mathbb B_e,\qquad
 \dim U\le \delta n,\qquad
 \rho(D)=\dim_{\F_2}\langle vv^{\mathsf T}:v\in D\rangle=O(n).
\]
Here $U$ is a binary subspace, $D$ is any binary set containing
zero, and $\mathbb B_e$ is the Hamming ball of fixed radius $e$.
For small enough $\delta=\delta(d,\gamma,e)>0$ we obtain
$s\ge 2^{\Omega(n)}$. Theorem~\ref{thm:cover}
only requires this condition on the terms that contribute to
the parity-dependent part of the ternary difference. It gives
a quantitative estimate for larger $\rho(D)$ and counts tables
outside the cover. No assumption is made on other inputs or
on the other side of this cut.

The key combinatorial fact is Theorem~\ref{thm:dict-hash}.
A set with small quadratic evaluation rank admits few linear
queries for which some joint answer is missing on the pair
sumset. Every nonzero combination of the queries can be taken
to have linear Hamming weight. We use this distance to keep
the corresponding bit flips distinguishable on large blocks.
A signed sum of flips then kills the covered terms exactly.

\subsection{Related work and relation to the earlier paper}
Krause and Pudl\'ak \cite{KP} and Grolmusz and Tardos \cite{gt}
developed lower bounds for two levels of modular gates, including
the prime or prime-power top setting under suitable hypotheses.
For coprime $q,m$, Chattopadhyay, Goyal, Pudl\'ak and Th\'erien
\cite[Theorem~1]{cgpt} give a linear size lower bound for
$\Mod_q$ in $\mathrm{CC}[m]$ without the depth-two restriction.
Their Corollary~9 already gives intersection of a nonempty
low-cost fiber with every weight residue. Multiply binary
equations by three and ternary equations by two to view them
modulo six. Here we require nonvanishing of a sparse function on
that intersection, even when an integral function is represented
using coefficients with denominators.

Tomar \cite[Theorem~3.40 and Remark~3.4]{tomar} proves exponential
lower bounds in particular for singleton top tests, and discusses
products in Chinese remainder coordinates and their complements.
An integer table can always be split into at most six weighted
residue tests. The interval $\{0,1,2\}$ and its complement each
project onto both factors of $\Z_2\times\Z_3$ and contain only
three points. Neither is a product. The cyclic-interval result
in \cite[Theorem~3.44]{tomar} uses bottom modulus three.
The preprint contributed by Tanaka
\cite[Theorems~1.2--1.3 and Remark~1.5(c)]{tanaka} allows
arbitrary accepting sets with a prime-power bottom modulus.
We keep both moduli equal to six.

Restrictions by low rank up to sparse errors in each row,
including over a single prime factor, appear in the study of
linear systems by Chattopadhyay and Wigderson
\cite[Lemmas~10--12]{CW}. For the AND target, Pago \cite{Pago}
studies circuits with syntactic symmetries, and Wittcop
\cite[Section~6]{Witt} studies bounds on odd coefficients and
gives a related character expansion. Our hypothesis is on the
parity labels relevant to a fixed derivative. It permits two
additional arbitrary summands from $D$ in each row.

\paragraph{What changes from \cite{R8}.}
We use the model, Chinese remainder reduction, alternating changes
of weight, control differences and block flips from the earlier
paper. That paper counts candidate tables for a prescribed
Walsh coefficient. Here the independent object of study is an
XOR representation, and the main estimate is the rank of its
two actual matrices of values. Simultaneous integral interpolation
on one side multiplies the short-relation threshold from the other
side. This removes two logarithmic factors from each denominator in
\cite[Theorem~1]{R8}. The previous odd-incidence estimate
\cite[Theorem~2]{R8} at $d=5$ allowed ten exceptional inputs.
Theorem~\ref{thm:odd} allows five and treats general $d$ as well.
The structural conditions here and in \cite[Theorem~5]{R8}
are different. Section~\ref{sec:comparison} separates them on
families of labels.

\paragraph{Guide to the proofs.}
Sections~\ref{sec:adic}--\ref{sec:rankproof} prove
Theorem~\ref{thm:ranks}, and Section~\ref{sec:gates} proves
Theorem~\ref{thm:main}. The structured bound uses the flip
operations of Section~\ref{sec:filters} and the binary lemma
of Section~\ref{sec:dictionary}. Section~\ref{sec:lean}
gives a finite, machine-checked specialization. Appendix~\ref{sec:corner14}
explores differences shared by the two components.
\section{A dimension bound from missing short sums}\label{sec:adic}

Let $p\in\{2,3\}$ and let $\zeta$ be a primitive $p$th root of
unity in a finite extension of $\mathbb Q_p$. Use the valuation
$v$ normalized by $v(\pi)=1$ for $\pi=1-\zeta$, with $v(0)=+\infty$.
Then $v(p)=p-1$. Indeed, $\pi=2$ for $p=2$, and
$\pi^2=-3\zeta$ for $p=3$. We write $v_p$ for the usual valuation
on rational numbers with $v_p(p)=1$. Congruence modulo $\pi^q$
means that the difference has valuation at least $q$.

\begin{lem}[Missing sums and character interpolation]\label{lem:adic}
Let $A\subseteq \F_p^r$, $b\in\F_p^r$, and $k,q\ge1$ be integers.
For every $1\le j\le k$ with $p\nmid j$, assume
\[
                       jb\notin jA,
\]
where $jA$ consists of sums of exactly $j$ members, with repetitions
allowed. Suppose there are coefficients $\lambda_a$ in the above
field, independent of $\theta$, such that
\[
             \sum_{a\in A}\lambda_a\zeta^{\theta\cdot a}
                \equiv \zeta^{\theta\cdot b}\pmod{\pi^q}
                  \qquad\text{for every }\theta\in\F_p^r .
\]
Put $t=k-\lfloor k/p\rfloor$. Then
\[
  (p-1)r\ \ge\ tq-(p-1)v_p((k-1)!)\ \ge\ tq-k+1 .
\]
In particular, for $q\ge4$ we have $r\ge kq/(2p)$.
\end{lem}

\begin{proof}
Let $J=\{1\le j\le k:p\nmid j\}$. Interpolate evaluation at
zero on polynomials of degree less than $t=|J|$ using the nodes
$j\in J$. The weights and an associated polynomial are
\[
   w_j=\prod_{i\in J\setminus\{j\}}\frac{-i}{j-i},
                \qquad Q(T)=1-\sum_{j\in J}w_j T^j .
\]
For $0\le h<t$, applying interpolation to $\binom{z}{h}$ gives
$\sum_{j\in J}w_j\binom{j}{h}=\binom{0}{h}$. Thus
$Q(1+Z)$ has no term of degree less than $t$. Each denominator
in $w_j$ divides, up to sign, $(j-1)!(k-j)!$, which divides
$(k-1)!$. Consequently all coefficients of $Q(1+Z)$ have valuation
at least $-D$, where $D=(p-1)v_p((k-1)!)$. We obtain
\[
       v(Q(u))\ge tq-D\qquad\text{whenever }v(u-1)\ge q .
\]
This calculation takes place in characteristic zero, so
interpolation is valid even when several nodes coincide modulo $p$.

For $\theta\in\F_p^r$ put
$u_\theta=\sum_{a\in A}\lambda_a\zeta^{\theta\cdot(a-b)}$.
The hypothesis gives $v(u_\theta-1)\ge q$. For $j\in J$, expand
$u_\theta^j$ and sum over $\theta$. Character orthogonality kills
every term because no $a_1,\ldots,a_j\in A$ have
$a_1+\cdots+a_j=jb$. Hence
\[
                 \sum_{\theta\in\F_p^r}Q(u_\theta)=p^r .
\]
Taking valuations proves the first inequality. The factorial
bound follows by summing
$\lfloor(k-1)/p^i\rfloor$ over $i\ge1$. Finally
$t\ge (p-1)k/p$ and $q\ge 2p/(p-1)$ suffice for the last claim.
\end{proof}

\noindent The restriction $p\nmid j$ avoids the automatic equality $ja=jb=0$
for each individual $a$ when $p\mid j$. It costs only a fixed
fraction of the available exponents. No bound on the number of
interpolation coefficients is needed.
\section{Integral interpolation on a weight class}\label{sec:inter}
Let $K=\mathbb Q_p(\mu_{6d})$ for $p=2$ or $3$, with ring
of integers $\mathcal O$, maximal ideal $\mathcal J$, and residue
field $\kappa$. Use the valuation in Section~\ref{sec:adic}.
A bar means reduction modulo $\mathcal J$. Roots of order prime
to $p$ retain their orders. A nontrivial $u$ of order $a$ prime
to $p$ cannot reduce to one, since
$1+u+\cdots+u^{a-1}=0$ would then reduce to $a$. Roots of
$p$-power order reduce to one. Thus the $d$ cosets $\xi^j\mu_6$,
for $\xi$ of order $d$, have disjoint images under reduction.

\begin{lem}[Transfer with arbitrary denominators]\label{lem:transfer}
Let $F$ on $\{0,1\}^l$ be a sum of at most $T$ characters with
labels in $\mu_6$ and coefficients in $K$. Assume that its
\emph{values} are integral and $\bar F$ is nonzero.
If $l\ge C_d\log(2T)$, then $\bar F$ is nonzero at a point in
every weight class modulo $d$.
\end{lem}
\begin{proof}
Compare the periodic transfer in \cite[Lemma~3.42]{tomar}.
Use contractions as in \cite{R8}, keeping the list in $K$.
Call a coordinate factored if the two slices of $\bar F$
satisfy $\bar F_1=\bar z\bar F_0$ for some $z\in\mu_6$.
On an unfactored coordinate replace $F$ by $F_1-zF_0$, choosing
the most frequent \emph{exact} label $z$ of the list in $K$.
The new values are integral, the reduction remains nonzero,
and at least a sixth of the terms vanish in $K$. After
$O(\log(2T))$ steps the reduction has factored on every remaining
coordinate. Thus it is a nonzero scalar times a pure character
with reduced labels in $\overline{\mu_6}$.

Suppose $\bar F$ originally vanished on weight class $j$.
The function
\[
 F+\sum_{u=1}^{d-1}\xi^{-ju}\xi^{u|y|}F
\]
had zero reduction everywhere, by the geometric sum.
Apply the preceding contractions to this whole expression.
Its first summand now has the nonzero pure reduction just
described. The other lists have at most $(d-1)T$ terms in
total, all with labels in the outside cosets on every remaining
coordinate. Continue contracting using a most frequent exact
outside label. At least a fraction $1/(6(d-1))$ of competing
terms disappears at each step, while the pure reduction stays
nonzero by disjointness of the reduced cosets. There are enough
coordinates to remove all competitors. This contradicts zero
reduction. Every contraction acts on integral function values,
even if individual summands of the list have denominators.
\end{proof}

In particular the corresponding transfer over either residue field
follows by lifting the characters and their coefficients.
For a mixed fiber of cost $s$, its exact indicator in $K$ uses
at most $3^s$ characters. Keep basis equations only and use
the two- or three-term character filter for each equation.
Thus a list on the cube integral only on that fiber can be
multiplied by this indicator before applying the lemma.
This also proves transfer of nonvanishing for finite-field
lists on a fiber. A nonempty fiber of sufficiently small
relative cost meets every weight class, by taking the list one.

\begin{lem}[Integral evaluation weights]\label{lem:weights}
Let $\mathcal Y$ be a mixed fiber of cost $s$ on $l$ bits and
$\mathcal W$ the $K$-span on $\mathcal Y$ of $T\ge1$
characters with labels in $\mu_6$. Suppose
$\log(2T)+s\le c_dl$. Fix $y_*\in\mathcal Y$ and any residue
$j$. There are weights $\lambda_y\in\mathcal O$, supported on
$y\in\mathcal Y$ with $|y|\equiv j\bmod d$, such that
\[
            f(y_*)=\sum_y\lambda_y f(y)
            \qquad(f\in\mathcal W).
\]
\end{lem}
\begin{proof}
Use an evaluation matrix of a basis, with points indexing rows.
Select a nonsingular square row minor of full column size with
minimum determinant valuation. Multiply on the right by the
inverse of this minor. The selected rows become the identity,
and all other entries are integral by Cramer's rule.
The columns thus have independent reductions.

These reductions remain independent on the required weight
class. Otherwise lift a nonzero dependence vector, taking
integral lifts of its entries. It gives a function of $\mathcal W$
with integral values on $\mathcal Y$, nonzero reduction there
and zero reduction on that class. Multiply by the exact fiber
indicator and apply Lemma~\ref{lem:transfer} with $T3^s$ terms.
This is impossible. A full minor on the class now has unit
determinant in the new basis. Its inverse has integral entries
and expresses the row at $y_*$ as required.
\end{proof}

\begin{lem}[Simultaneous character approximation]\label{lem:approx}
Let $B(y)\in\F_p^r$ be a column vector on $\mathcal Y$.
Suppose each coordinate has an integer-valued lift on the cube,
reducing to that coordinate modulo $p$, and all lifts belong
to the span over $K$ of a common set of $T$ characters with
labels in $\mu_6$. If $\mathcal Y$ has cost $s$ and $s+q\log(2+T)\le c_dl$ for an integer
$q\ge1$, then for every $y_*$ and weight class $j$ as above,
one set of integral weights supported on that class satisfies
\[
 \sum_y \lambda_y\zeta^{\theta\cdot B(y)}
       \equiv \zeta^{\theta\cdot B(y_*)}\pmod{\pi^q}
                 \quad(\theta\in\F_p^r).
\]
\end{lem}
\begin{proof}
Include the constant character. All products of at most $q-1$
labels from this set number at most $(1+T)^q$. Apply
Lemma~\ref{lem:weights} to their span, reducing $c_d$ if needed.
Lift $\theta$ to integer coordinates and write $L(y)$ for
the resulting integer linear combination of the lifts.
The weights reproduce at $y_*$ each polynomial
$\binom{L(y)}{u}$, $0\le u<q$, exactly in $K$.
For every integer $L$,
\[
      \zeta^L=(1-\pi)^L\equiv
               \sum_{u=0}^{q-1}(-\pi)^u\binom{L}{u}
                       \pmod{\pi^q}.
\]
For negative $L$ the integer binomial series converges in $K$.
Since the weights are integral, the error still has valuation
at least $q$ after summation. The label set and weights were
chosen before $\theta$.
\end{proof}

\paragraph{Lifting the lists in~\eqref{eq:pair}.}
A sign list for $P$ lifts termwise by integer representatives of
coefficients. For $a$, let $\omega$ generate $\mu_3$ in $\F_4$.
The trace $\operatorname{Tr}_{\F_4/\F_2}(\omega z)$ fixes
$z\in\F_2$. Lift $\omega$ to a primitive cube root $\eta$,
and each coefficient to $\Z[\eta]$. Multiply the lifted list by
$\eta$ and add its conjugate under $\eta\mapsto\eta^{-1}$.
The result is integer valued and reduces to $a$ modulo two.
This at most doubles the number of labels. Restricting any
variables to constants leaves all labels on the others in the
same projected sets, regardless of the assignment. Thus the
common sets in Lemma~\ref{lem:approx} are independent of the
number of rows chosen.
\section{Excluding short column sums}\label{sec:rankproof}
In this section all unqualified weight classes are taken modulo
$d$. A translated profile is allowed in every argument.
The following observation allows us to keep or discard columns
using a small number of evaluations.
\begin{lem}[Column test]\label{lem:column}
Let $M$ be a matrix over $\F_p$ with columns indexed by a
mixed fiber $\mathcal Y$ of cost at most $\delta_d l$ on $l$
bits. Multiply column $y$ by a bit $\beta(y)$ to form $B_y$.
Suppose the entries of $B_y$, as functions of $y$, have integer
lifts on a common set of at most $T$ labels as in
Lemma~\ref{lem:approx}. For $y_*\in\mathcal Y$ and a residue $u$,
suppose $B_{y_*}$ is outside the span of any at most $k$
columns $B_y$ with $|y|\equiv u$. If $l\ge C_d\log(2+T)$, then
\[
                  \rank_{\F_p} M\ge c_d k l/\log(2+T).
\]
\end{lem}
\begin{proof}
Take $\rank M=r$ independent rows of $M$. Restricting to
these coordinates preserves and reflects all column relations,
including after scalar multiplication. Apply
Lemma~\ref{lem:approx} on these coordinates with
$q=\lfloor c'_d l/\log(2+T)\rfloor\ge4$. Combine weights on
identical vectors. The hypothesis forbids $jB_{y_*}$ from
being a $j$-term sum for $j\le k$ prime to $p$, since division
by $j$ would give a forbidden span. Lemma~\ref{lem:adic} proves
the claim, as the hypothesis also excludes the zero column
at $y_*$.
\end{proof}

\paragraph{Changing a record.}
At fixed columns and fixed control assignments, consider the word
of $h$ bits on a common row $x$. If their number is $N$ and
$N(A+E)\le c_dm$, one can add to any attained word any binary
sum of vectors
\begin{equation}\label{eq:toggle}
               \big(R(r+s_j)\oplus R(r'+s_j)\big)_{j=1}^N
                           \qquad (r,r'\in\Z_d),
\end{equation}
where $s_j$ is the weight of the column and control assignment
in position $j$. In fact hold all $h$ bits and require
$|x|\equiv r$, then hold all $a$ bits and require $|x|\equiv r'$.
The first test has log length $O(NE)$ in characteristic three,
since $h=P^2$ and a bit or its complement tests a value.
The second has log length $O(NA)$ in characteristic two.
Both tests are nonzero at the current row, and transfer on
$\mathcal X$ is valid by Lemma~\ref{lem:transfer}.
Equation~\eqref{eq:pair} gives precisely the desired change.
Repetition allows the binary span. Equal offsets are always
changed together.

For the offsets $0,1,2$ the vectors in~\eqref{eq:toggle}
span $\F_2^3$. Otherwise some nonzero polynomial
$f$ of degree at most two in the cyclic shift $D$ has
$f(D)R$ constant. Take a nonconstant Fourier mode of $R$ in
a splitting field of characteristic two. Such a mode exists
by oddness of $d$. Its eigenvalue is a nontrivial $d$th root.
No such root can satisfy $f$, since nonzero elements of
$\F_2$ and $\F_4$ have orders dividing three. The same freedom
holds on any subset and any common translate of these offsets.

\begin{proof}[Proof of Theorem~\ref{thm:ranks}]
Take $\delta_d$ small enough to spend at most half of each
transfer or interpolation budget on the fiber indicator.
Take $C_d$ sufficiently large so that the constant-slot tests fit
and every floor below is at least half its argument.
First work on the two fibers without prescribing weight classes.

\paragraph{Characteristic three.}
Choose residues so that one change of row weight will
separate all the competing columns from one reference column.
There exist $r,s$ not congruent
modulo the least period $e$ of $R$ such that
\[
              (R(r),R(r+1))=(R(s),R(s+1)).
\]
Indeed $e\mid d$ and $e\ge5$, whereas there are only four
pairs. The word $D_0(j)=R(r+j)\oplus R(s+j)$ has zeros
at $0,1$ and also has a one. Take a consecutive pair
$L,L+1$ on which its values differ, choosing the
orientation of the transition to hit a nonzero coefficient.
For a single control value $z$ it suffices to choose
$L$ with $D_0(L+z)=1$. Now choose $y_*$ of weight $L$ modulo $d$
and competitors of weight zero modulo $d$, using transfer on $\mathcal Y$. Let $Z$ be the set of control values with nonzero coefficient (one dummy value of
weight zero without a control). For $y_*$ choose a row $x_0$ of weight $r$ modulo $d$
where all the $P_z$ in use vanish. This is possible by
\eqref{eq:toggle} on the offsets in $L+Z$, then holding the reference squares while prescribing the row weight. Take
\[
 \beta(y)=\prod_{z\in Z}(1-P_z(x_0,y)^2),\qquad
 B_y=\beta(y)\,M_3(\cdot,y).
\]
The marked column agrees with the original one at $y_*$.
Its entries lift using at most $(1+s_3)^5$ common labels.
There are at most two squared factors and one linear factor.

Consider any $k=\lfloor c'_d m/A\rfloor$ competing columns,
ignoring those with $\beta=0$. At $x_0$ all the reference
and retained squares are zero.
From this row hold the $a$ bits of all
retained and reference positions and prescribe $|x|\equiv s$.
This single change has log cost $O((k+1)A)$.
Every retained competitor stays zero and just the desired
reference term survives. The initial choice required only
$O(A+E)$ log cost. Lemma~\ref{lem:column} now gives
\eqref{eq:rank3} with the claimed denominator. For instance, for the zero
class modulo five and $\lambda=(-1,1)$ we may take $r=1$, $s=2$,
$L=4$. The offset pairs $0,1$ and $4,0$ change by $(0,0)$ and
$(1,0)$ respectively.

\paragraph{Characteristic two.}
The case of a single binary slice follows by fixing the
control, translating $R$ and using the no-control case below.
Thus in the controlled case take $\nu=(1,1)$.
Use $M_2$ itself, with $\beta=1$ and $O(1+s_2)$ projected
labels for the integer lifts. Its bit is the XOR of a bit $h'$
and a profile $R'$. Without a control these are $h,R$.
With a control they are $h_0\oplus h_1$ and
$R'(r)=R(r)\oplus R(r+1)$. This latter profile is nonconstant.
A constant difference would be zero by oddness of the cycle
and would force $R$ constant. The bit $h'$ has log length
$O(E)$ over $\F_3$, by multiplying the two signs $1+h_z$
when needed.

Take $|y_*|\equiv0$ and competing columns of weight one.
If the reference column were a sum of at most
$k=\lfloor c_dm/E\rfloor$ such columns, hold their $h'$ bits
and the reference $h'$ bit on the row side. All row weights
$r$ can still be attained. The proposed relation makes
$R'(r)\oplus bR'(r+1)$ constant, with $b$ the parity of
the number of summands. For $b=0$ this contradicts
nonconstancy, and for $b=1$ it contradicts the same odd-cycle
argument. Apply Lemma~\ref{lem:column} to obtain~\eqref{eq:rank2}.

\paragraph{Restricting the weights.}
A linear combination of columns of either original matrix has
its labels among the projected labels of the corresponding list,
since summing coefficients does not enlarge this common set.
Transfer on $\mathcal X$ shows that any relation valid on a
prescribed row weight class already holds on the whole fiber.
Restriction therefore preserves rank. The analogous argument
for row relations on $\mathcal Y$ still works after the row
restriction. This proves the two simultaneous restrictions.
\end{proof}
\section{Counting the original tables}\label{sec:gates}
We give details of the reduction from \cite{R8} so that the
gate and wire proof is self-contained. Put $u_j=w_j\bmod2$
and $v_j=w_j\bmod3$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the normalization alone assume
$\log(2+s)+\log n\le\eta_d n$ for sufficiently small $\eta_d>0$.
This includes the case $s\le n^K$ for fixed $K$ and large $n$. A bottom table
modulo two is affine in its parity bit at each value of the
ternary argument. Fourier expansion in that argument gives
three cube-root terms with affine multipliers. Each physical
bit has the two-term expression
$(\omega^{x_i}-1)/(\omega-1)$, so this gives $O(n+1)$
pure terms per table. Modulo three the same table has form
\begin{equation}\label{eq:table}
 F_j(v_j\cdot x)+(-1)^{u_j\cdot x}G_j(v_j\cdot x),
                     \qquad \deg F_j,\deg G_j\le2,
\end{equation}
by taking half-sums and half-differences of the two parity
slices and interpolating. Substitution of
$x_i=(1-(-1)^{x_i})/2$ gives $O((n+1)^2)$ pure sign terms.

Let $a'=C\bmod2$, $b'=C\bmod3$. A constant column of the top
truth table at $b'=t$ cannot be reached for large $n$.
Otherwise $1-(b'-t)^2$ would be nonzero but vanish on a whole
weight class, contrary to Lemma~\ref{lem:transfer}. On the
reached columns there are therefore only the literals $a'$ and
$1-a'$. If only one orientation occurred, the literal would
compute the nonconstant target, again violating transfer.
Complete any unused columns by literals. A nonconstant bit
on three residues is $(b'-t)^2$ or its complement. Thus
$a=a'+\epsilon$ over $\F_2$ and $P=b'-t$ over $\F_3$ satisfy
\eqref{eq:pair} with $A+E=O(\log(2+s)+\log n)$.
In particular when $s\le n^K$ we have $A,E=O_K(\log n)$.
Assume this polynomial bound for the incidence argument.

For each input $i$ cut the other bits into two nearly equal
sets. Apply Theorem~\ref{thm:ranks} to $P_1-P_0$.
Each table ignoring $i$ disappears. For a coefficient $w=w_{ji}$ write the table rows before
differencing as $R_t(y)=T_j(t+w_j|_Y\cdot y)$ for $t\in\Z_6$.
Every row after differencing has the form $R_{t+w}-R_t$.
Along each orbit of $t\mapsto t+w$ these rows sum to zero,
including over a field of characteristic dividing the orbit size.
There are $\gcd(6,w)$ disjoint orbits, hence the rank contribution
is at most $6-\gcd(6,w)$. In particular,
\[
  5|\{j:w_{ji}\ne0\}|\ \ge\ \rank_{\F_3}(P_1-P_0)
              \ \ge\ c_{d,K}\, n^2/\log^2 n .
\]
One input gives the gate count and summation gives the wires.
The binary bound gives the same conclusion separately for
the tables with nonzero binary difference.

Finally absorb all tables with zero row into the constant.
If more than $n^3$ tables remain, they supply at least $n^3$
wires as well. Otherwise take $K=3$ above. This removes the
size assumption from the two total bounds.
\end{proof}

\begin{cor}[Both projections of an incident row]\label{cor:escape}
Fix $s\le n^K$, an input $i$ and a balanced cut $X,Y$ of
the other coordinates. Fix binary subspaces $U_X,U_Y$ and
ternary subspaces $V_X,V_Y$ on the respective sides of
sufficiently small relative dimension. The following two
sets each have size $\Omega_{d,K}(n^2/\log^2 n)$, with
constants also depending on the balance.
\begin{enumerate}
\item incident tables with $u_j|_X\notin U_X$ and
$u_j|_Y\notin U_Y$ contributing a nonzero ternary difference,
\item incident tables with $v_j|_X\notin V_X$ and
$v_j|_Y\notin V_Y$ contributing a nonzero binary difference.
\end{enumerate}
The sets need not consist of the same indices.
\end{cor}
\begin{proof}

The first assertion follows from Corollary~\ref{cor:twosides}
below. In particular, merely fixing the row-side parity
labels would still leave quadratic monomials with many
different functions on the column side as coefficients.

For the second assertion restrict to the zero fibers of bases
of $V_X,V_Y$. When the ternary label belongs to $V_X$, the
table modulo two is affine in $x$ on this fiber, and all such
contributions together have rank at most $|X|+1$. The analogous
terms on the other side add at most $|Y|+1$. Each remaining
table has rank at most six. The lower bound for $a_0+a_1$ on
the fibers proves the assertion.
\end{proof}
\section{Which prime components must touch each input?}
We count separately the input coefficients that survive
reduction modulo two and modulo three. These statements
concern the circuit under the polynomial size assumption.
A table may occur in both counts.

\begin{thm}[Prime components]\label{thm:odd}
Assume $s\le n^K$. Except for at most one input $i$, there are
$\Omega_{d,K}(n^2/\log^2 n)$ tables with $v_{j,i}\ne0$.
Except for at most six inputs $i$, there are
$\Omega_{d,K}(n^2/\log^2 n)$ tables with $u_{j,i}\ne0$.
The latter count can require $G_j$ in~\eqref{eq:table}
to be nonzero. For $d=5$ the second exception count can be reduced to five.
\end{thm}
\begin{proof}
For two specified control positions take the binary sum of $a$
over the four assignments. With the corresponding XOR of the
four $h$ bits this gives a solution with profile
$(I+D)^2R$ in characteristic two, nonconstant since
$(I+D)^2=I+D^2$ and $d$ is odd. The new square root can be the
new bit itself. Its sign is the product of the four old signs
and has polynomial length. Apply~\eqref{eq:rank2} to the
remaining bits on a balanced cut. Any table with both ternary
coefficients zero is affine in the control bits modulo two,
so it disappears. The others give rank at most six each after
summing, since the result is still a table of the same remaining
form. Choose the two inputs of smallest ternary incidence. The larger count is at least half the size of the union.

\paragraph{Control assignments.}
For the second assertion we construct a set $Z$ of control
assignments, all of nonzero weight modulo $d$, such that
evaluation at zero on ternary polynomials of degree at most
four is in the span of evaluations on $Z$.

For all $d$ take seven controls and let $Z$ consist of the
layers of weights $3,6$. For any such polynomial $f$,
\[
                 f(0)=\sum_{|z|=3} f(z)-\sum_{|z|=6}f(z)
                          \quad\text{over }\F_3 .
\]
Indeed on a squarefree monomial of degree $j=0,\ldots,4$
the signed counts $\binom{7-j}{3-j}-\binom{7-j}{6-j}$ are
$28,9,0,-3,-3$, with negative lower indices giving zero.
This uses only three weight offsets, all distinct because
$\gcd(d,6)=1$.

For $d=5$ use just six controls and $Z$ consisting of the layers
of weights $1,3,4,6$.
Over $\F_3$ every polynomial $f$ of degree at most four on
their cube satisfies
\begin{equation}\label{eq:six}
 f(0)=-\sum_{|z|=1} f(z)+\sum_{|z|=3}f(z)
                +\sum_{|z|=4}f(z)-f(\mathbf1).
\end{equation}
Indeed on a squarefree monomial of degree $j$ the four
sums use counts $\binom{6-j}{w-j}$ for $w=1,3,4,6$,
with the signed totals $28,18,9,3,0$ for $j=0,\ldots,4$.

\paragraph{A monochromatic set.}
Fix all noncontrols to zero and color $Z$ by the bit $h$.
For one color class $B$, evaluation at zero on every polynomial
of degree at most two is a linear combination of evaluations
on $B$. Otherwise each color would admit a quadratic
vanishing on it and equal to one at zero, by linear algebra.
Their product would contradict the property of $Z$. Choose
coefficients $c_z$ on $\{0\}\cup B$ with $c_0=1$ annihilating
every quadratic, and put
\[
                Q(x,y)=\sum_{z\in\{0\}\cup B} c_z P(x,y,z)
\]
on a balanced cut of the other bits.
Every term with parity constant on the controls, or with
$G_j=0$, vanishes. Each surviving term is a table of the remaining linear form
and still has rank at most six.

\paragraph{Separating the reference.}
We use only the slots in $Z'=\{0\}\cup B$. There the initial
$h$ readings depend only on the weight offsets, since $B$ is
monochromatic and only the origin has offset zero.
Let $\mathcal M$ be the binary span of translates of $R+DR$.
It is also the span of all differences of translates by
telescoping. The map $I+D$ is bijective on $\mathcal M$,
because it preserves this space and its kernel consists of
constants, whereas the words in $\mathcal M$ have even sum
on an odd cycle. Put $S=\{|z|\bmod d:z\in Z'\}$.
On every translate of $S$ the space $\mathcal M$ projects onto
all words. For $S\subseteq\{0,3,6\}$ use the three-offset
argument of Section~\ref{sec:rankproof} with $D^3$ in place
of $D$. Cubing a nontrivial $d$th root preserves its order,
so a nonzero polynomial of degree at most two over $\F_2$ cannot
annihilate that mode. For the six-control construction,
$S\subseteq\{0,1,3,4\}$ modulo five. Here $\mathcal M$ is the
whole even-sum space. Indeed a primitive fifth root has four
conjugates under squaring, so a nonconstant binary profile has
all four nonzero Fourier frequencies. Differencing removes the
constant, and translations span all remaining modes by Fourier
inversion. Extension of the scalar field preserves rank.

Choose $M\in\mathcal M$ with $(I+D)M$ equal to $[j=0]$ on $S$.
Keep $y_*=0$ and change the row from zero to $x_0$ by
\eqref{eq:toggle} so the readings become $M(1+|z|)$ on $Z'$.
Mark columns by agreement with this word at $x_0$.
For any $k=\lfloor c_{d,K}n/\log n\rfloor$ marked columns of
weight one modulo $d$, apply the same mask $M$ to the joint
readings of these columns and the reference, using \eqref{eq:toggle}.
All competitor squares become zero. Only $P(x,y_*,0)$ is
nonzero among the reference slots, and $c_0=1$.
There are $O_d(1)$ slots per column. The marker is a product
of prescribed square tests, so the marked lifts have common
log length $O_{d,K}(\log n)$. Lemma~\ref{lem:column} gives
$\rank_{\F_3}Q=\Omega_{d,K}(n^2/\log^2 n)$.
Taking the prescribed number of controls of smallest odd
incidence among the tables with $G_j\ne0$ proves the claim.
\end{proof}
\section{Removing many parity labels from a fixed matrix}
\label{sec:filters}

The two lemmas below allow arbitrary list lengths subject to
their stated block sizes. We use polynomial lengths for
Corollary~\ref{cor:twosides}. Our independent changes of a
Boolean record follow the block flips of \cite{R8}. The rank
estimate will be applied after a linear combination of flips
on each side of a cut. This also proves
the first assertion of Corollary~\ref{cor:escape}.

\begin{lem}[Independent changes for different flips]\label{lem:flips}
Use disjoint blocks of base bits, one unflipped reserve
and $b$ others. Assume \eqref{eq:pair} on the full cube. The flip patterns $\sigma$ are distinct
members of $\F_2^b$. A bit of pattern $\sigma$ specifies
whether to complement every base bit of that block.
The positions outside the blocks are fixed separately
for each reading. Each of $N$ readings uses one of these
patterns and has outside weight $j$ modulo $d$.
If each block, including the reserve, has size at least
$C_d N(A+E)$, then for each pattern independently one
can change all $h$ readings of that pattern by a common
mask $M_\sigma(j)$, where
\[
 \mathcal M=\operatorname{span}_{\F_2}
   \{\,R(r+\cdot)+R(r+1+\cdot):r\in\Z_d\,\},
                    \qquad M_\sigma\in\mathcal M .
\]
Afterwards any prescribed vector of base weight residues
on the blocks may be required while keeping these readings.
\end{lem}
\begin{proof}
Hold the $h$ word and prescribe each base weight $z_i$
in turn by transfer in that block. Next hold the $a$ word
and increment the reserve weight by one. The log costs
are $O(NE)$ and $O(NA)$ as before. For the formal full set of
offsets $j$ the resulting change in a pattern is
\[
   (R+DR)\big(j+c_\sigma+z_0+
                   \textstyle\sum_{i=1}^b(-1)^{\sigma_i}z_i\big),
\]
where $D$ is the forward shift and $c_\sigma$ is the total size
of the flipped blocks. These arrays span the direct sum
of copies of $\mathcal M$. Indeed, suppose a binary functional
with coefficients $f_{\sigma,j}$ annihilates them for all $z$.
Over a splitting field of characteristic two, each nonzero
Fourier mode $u$ of $R+DR$ has frequency
$u(1,(-1)^{\sigma_1},\ldots,(-1)^{\sigma_b})$ in $z$.
This identifies $u,\sigma$ since $d$ is odd. The zero mode
is absent. Hence $\sum_j f_{\sigma,j}\xi^{uj}=0$ for each
pattern and each such mode, with $\xi$ a primitive $d$th root.
This annihilates every translate of $R+DR$ separately on
each pattern. This proves the span claim by duality. Project
to the readings, repeating coordinates as needed. The final
weight prescription uses the first transfer again.
\end{proof}

The masks in $\mathcal M$ project onto all binary words on
$0,1,2$, by the argument in Section~\ref{sec:rankproof}.
Moreover $(I+D)\mathcal M=\mathcal M$. Constants are the
kernel on the whole cycle, and every member of $\mathcal M$
has even sum on the odd cycle.

\paragraph{Row patterns.}
For the next lemma partition the $n$ bits into $X,Y$ and
one control. Take $M$ flips $v_\sigma$ on $X$, including zero.
Reserve at least a fixed positive fraction of $X$ unflipped.
Partition the other coordinates by their vector of membership
in these flips. Suppose among the resulting blocks we can
keep large ones of size at least $b_0$ so that all $M$ flips
are still distinct there. Take $b_0$ no larger than the size
of the reserve and assume $b_0\ge C_{d,\epsilon} M(A+E)$.
For fixed nonzero $c_\sigma\in\F_3$ our row operation is
\[
             F(x,y)\longmapsto \sum_\sigma c_\sigma F(x+v_\sigma,y).
\]
Here and below additions in physical arguments mean bitwise XOR.

\paragraph{Column patterns.}
Take five disjoint subsets of $Y$, each of size at least
$\epsilon n$ and leaving at least $\epsilon n$ other positions,
where $\epsilon>0$ is fixed and sufficiently small. For the trivial operation we only require $|Y|\ge\epsilon n$. Use the patterns $\tau$ of weight
zero or three on these five subsets, with masks $w_\tau$ and
coefficients $d_0=1$, $d_\tau=-1$ at weight three.
The operation is $\sum_\tau d_\tau F(x,y+w_\tau)$.
It annihilates any polynomial of degree at most two in the five
flip bits over $\F_3$. The numbers of triples containing a
fixed set of size $0,1,2$ are $10,6,3$ respectively.

\begin{lem}[Rank after the two operations]\label{lem:filter}
Under the preceding pattern and size assumptions and
\eqref{eq:pair}, the matrix
\[
  Q(x,y)=\sum_{\sigma,\tau}c_\sigma d_\tau
          (P_1-P_0)(x+v_\sigma,y+w_\tau)
\]
has ternary rank at least
$c_{d,\epsilon} b_0 n/(M^2(A+E)E)$.
The statement also holds with only the trivial column pattern.
\end{lem}
\begin{proof}
Choose one row pattern $\sigma_*$ and an element $M_*\in\mathcal M$
such that $(I+D)M_*$ has values $(1,0,0)$ at $0,1,2$.
Write $M_{\sigma_*}=M_*$ and $M_\sigma=0$ otherwise.
Let $e_\tau=[\tau\ne0]$ and $z=0,1$ be the control bit.

We first produce a base $x_0,y_*$ with
\begin{align}
 |y_*+w_\tau|&\equiv e_\tau\pmod d,\label{eq:yweights}\\
 h(x_0+v_\sigma,y_*+w_\tau,z)
          &= M_\sigma(e_\tau+z+1).\label{eq:markers}
\end{align}
For this application of Lemma~\ref{lem:flips}, use the large
row blocks, the five column blocks and the remaining column
positions, with the row reserve unflipped. Small row blocks
may be fixed, their contributions merely translating the
offsets separately for each pattern. Every pair $(\sigma,\tau)$
has a distinct pattern, and its two control slots differ in
weight by one. Both readings can therefore be set arbitrarily.
The block weights can then be prescribed. On each column block
of size $s$ choose the base weight $u$ solving
$s-2u\equiv 3^{-1}\pmod d$. Choose the remaining column
weight to make $|y_*|\equiv0$. Flipping a triple now adds one.
For the trivial column operation just use all $Y$ as the
remaining column block. In both cases the size hypotheses
are met after adjusting constants and, if necessary, taking
$b_0$ smaller by a fixed factor depending on $\epsilon$.

Fix the column flip blocks to their assignments at $y_*$,
leaving at least $\epsilon n$ free column bits.
Use the column of $Q$ at $y_*$ as reference and competitors
whose free weight is one greater modulo $d$. Mark each column
by the indicator that \eqref{eq:markers} holds at $x_0$ for
all its slots. The reference passes. The resulting marked entries
have integer lifts on a common list of log size $O(ME)$. For this,
use the linear combination of the lifted $P$ values multiplied
by at most $22M$ prescribed square tests ($P^2$ or $1-P^2$).
Here $O(M)$ summands in the linear combination use the same
projected labels on the free column bits.

Consider $k=\lfloor c_d b_0/(M(A+E))\rfloor$ retained competitors.
Vary only the large row blocks and row reserve.
Their flip patterns are distinct, and each fixed small row
contribution is the same for that pattern across all columns.
It can be absorbed by translating its mask in $\mathcal M$.
Apply Lemma~\ref{lem:flips} with $O((k+1)M)$ slots, using
$M_\sigma$ on the column and control weights. In every competitor
the change is exactly the marker value, by the extra unit
of weight. Thus every competitor square becomes zero. In
the reference the new word is
$(I+D)M_\sigma(e_\tau+z)$, a singleton at
$(\sigma_*,0,0)$. Its coefficient in $Q$ is nonzero.
For the free column bits the budget
$\epsilon n\ge C_d\log(2+T)$ of Lemma~\ref{lem:column}
holds with the marker list size $T$, since $\log(2+T)=O(ME)$
and $n\ge b_0\ge C_{d,\epsilon} M(A+E)$.
That lemma gives the bound. The multiplication
by the marker and the column restriction can only decrease
the rank being bounded.
\end{proof}

\begin{cor}[Avoiding subspaces on both sides]\label{cor:twosides}
The first assertion of Corollary~\ref{cor:escape} holds.
\end{cor}
\begin{proof}
On each side choose five disjoint pools of linear size,
leaving a linear reserve. In each pool take the support of
a vector orthogonal to the given binary subspace and of
weight at least half the pool size. This is possible since the
kernel has dimension at least half the size, and an information
set can be filled with ones. Use the zero and triple patterns
with the coefficients above on both sides. This satisfies
Lemma~\ref{lem:filter} with $M=11$ and $b_0=\Omega(n)$.
If the row parity label lies in $U_X$, each flip preserves its
sign. The ternary input to the table is affine in the five
flip bits, since their supports are disjoint. Both terms of
\eqref{eq:table} are thus annihilated. The same holds on the
column side for $U_Y$. Every other table contributes at most
rank six, since both operations are linear matrix multiplications.
This proves the assertion.
\end{proof}
\section{A linear map missing a value on a sumset}\label{sec:dictionary}
We need a small number of parity queries whose joint values omit
a specified pattern on all pair sums. The queries must also give
well-separated flips. For $D\subseteq\F_2^m$ let
\[
 \rho(D)=\dim_{\F_2}\langle uu^{\mathsf T}:u\in D\rangle .
\]
This is the rank of the evaluation matrix on $D$ of the monomials
$u_i u_j$, $i\le j$, including the linear functions $u_i^2=u_i$.
In particular $\rho(D)\le |D|$. Under a linear map $L$ it cannot
increase, by $M\mapsto LML^{\mathsf T}$.

\subsection{Symmetric matrices over the binary field}
For a space $B$ of symmetric matrices write $\Delta B$ for its
diagonal image and $Bx=\{Mx:M\in B\}$. One can use general
compression bounds for the linear matrix $M\mapsto Mx$ in the
variable $x$. For instance \cite[Theorem~1.1 and Corollary~1.3]{MZ}
give a compression of cost at most $4\max_x\dim Bx$ over $\F_2$.
If the maps send a common subspace $B'$ of codimension $a$ into
a common space $W$ of dimension $b$, then $\dim\Delta B\le a+b$.
Indeed for $M\in B'$ and $v\perp W$ we have
$v\cdot\operatorname{diag}M=v^{\mathsf T}Mv=0$.
In our symmetric setting a parity argument gives constant one.

\begin{lem}[Diagonal image and evaluation]\label{lem:diag-eval}
For every space $B$ of symmetric $m\times m$ matrices over $\F_2$,
\[
                    \dim\Delta B\le\max_{x\in\F_2^m}\dim Bx .
\]
If $m>64$ and $\dim\Delta B>m/4$, a uniform $x$ satisfies
$\dim Bx\ge m/256$ with probability at least $15/16$.
\end{lem}
\begin{proof}
Write $r=\dim\Delta B$ and choose an $r$-dimensional coordinate
subspace $S$ on which the diagonal vectors span the dual space
under the dot product. Count the pairs
\[
       (x,y)\in S^2\quad\text{such that}\quad
                 x^{\mathsf T}My=0\quad(M\in B).
\]
Swapping the two entries preserves the set. The only fixed pair
is $(0,0)$, since $x^{\mathsf T}Mx=x\cdot\operatorname{diag} M$.
The count is odd. For fixed $x$ the allowed $y$ form a subspace,
so some $x$ allows only $y=0$. The restrictions of the vectors
$Mx$ to the chosen coordinates then have rank $r$.

Suppose $E=\{x:\dim Bx<m/256\}$ has density at least $1/16$.
Its span $W$ has codimension at most four. Each point of $W$ is
a sum of at most $48$ members of $E$. Indeed, on a shortest path
from zero using steps in $E$, translates of $E$ at every third
vertex are disjoint, since an intersection shortens the path.
There are at most $16$ such translates. Subadditivity gives
$\dim Bx\le48m/256$ for all $x\in W$. If $J$ has a basis of
$W$ as columns, the diagonal image of $J^{\mathsf T}BJ$ is
$J^{\mathsf T}\Delta B$, by symmetry and $v_i^2=v_i$.
Its dimension is greater than $m/4-4$, whereas every evaluation
has dimension at most $48m/256$. This contradicts the first part.
\end{proof}

\subsection{Forcing one answer to depend on the others}
Missing a value under a surjection to $\F_2^k$ is equivalent to
avoiding an affine subspace of codimension $k$. In the terminology
of affine blocking sets \cite{BT}, we ask for a witness that
$D+D$ fails to meet such a subspace. We also control every
nonzero vector in the space of its defining equations.

\begin{thm}[Missing value with linear distance]\label{thm:dict-hash}
Let $D\subseteq\F_2^m$, $T=1+\rho(D)/m$ and $T\le m/65536$.
There are independent $v_1,\ldots,v_k\in\F_2^m$ with $1\le k\le6147T$
such that every nonzero linear combination has weight at least
$m/16$, and
\[
   (0,\ldots,0,1)\notin
      \{(v_1\cdot u,\ldots,v_k\cdot u):u\in D+D\}.
\]
\end{thm}

\begin{proof}
\emph{Distance.} Write $h=\lfloor m/2\rfloor$ and choose an
$m\times h$ binary matrix $J$ such that $|Jx|\ge m/16$ for
every $x\ne0$. For a uniform random matrix the failure
probability is at most $2^{h-m(1-H_2(1/16))}<1$, where $H_2$
is binary entropy. Indeed, every word of weight at most $m/16$
has probability at least $2^{-mH_2(1/16)}$ under independent
Bernoulli$(1/16)$ bits. Use the resulting ball-size bound for
each uniform $Jx$ and sum over $x\ne0$.
It suffices to find independent queries with the missing value
on $D'=J^{\mathsf T}D$ and then apply $J$ to the queries.

\emph{A common set of kernels.}
Put $B=\langle uu^{\mathsf T}:u\in D'\rangle$,
$\rho'=\dim B$, $t=\lceil1024(1+\rho'/h)\rceil$.
For $H\le\F_2^h$ put $B_H=\{M\in B:MH=0\}$. There exist
$x_1,\ldots,x_t\in\F_2^h$ such that simultaneously for
$a\in\F_2^t$,
\begin{equation}\label{eq:allkernels}
 \dim\Delta B_{H_a}\le h/4,\qquad
 H_a=\left\{\sum_i c_i x_i:c\in\F_2^t,\ c\cdot a=0\right\}.
\end{equation}
Take independent uniform $x_i$. For a fixed $a\ne0$, the images
of a basis of $a^\perp$ are $t-1$ independent uniform samples,
since a uniform linear map stays uniform under a change of basis
in its domain. Impose the corresponding kernel constraints in
sequence. Until the diagonal dimension falls to $h/4$ or below,
each step reduces the current space dimension by at least $h/256$
except with conditional probability at most $1/16$, by
Lemma~\ref{lem:diag-eval}. The reduction equals the dimension of
the evaluation image. On failure there were at most
$256\rho'/h\le(t-1)/4$ large reductions.
For specified positions, the probability that all are small
while the process is still above threshold is at most $1/16$
to the number of these positions, by conditioning successively.
A union bound over the positions of the small reductions gives
failure probability at most
$2^{t-1}(1/16)^{3(t-1)/4}=2^{-2(t-1)}$.
Even after summing over all nonzero $a$ this is less than one.
The case $a=0$ follows by inclusion.

\emph{A quadratic relation on the set.}
Fix such $x_i$. Let $K$ be the space of tuples
$(y_1,\ldots,y_t,z)\in(\F_2^h)^{t+1}$ satisfying
\begin{equation}\label{eq:graph}
          u\cdot z=\sum_i(u\cdot x_i)(u\cdot y_i)
              \qquad (u\in D').
\end{equation}
For each $a\in\F_2^t$ the image of $z+\sum_i a_i y_i$ on $K$
has dimension at least $3h/4$. Indeed, if $w$ is perpendicular to
this image, $(a_1w,\ldots,a_tw,w)$ is a row combination of the
system. Using the same coefficients on $uu^{\mathsf T}$ gives
$M\in B$ with $Mx_i=a_iw$ and $\operatorname{diag}M=w$.
Hence $M\in B_{H_a}$, and \eqref{eq:allkernels} bounds the
perpendicular space by $h/4$.

For a uniform tuple in $K$, the probability of
$z\in W=\langle x_1,\ldots,x_t,y_1,\ldots,y_t\rangle$ is at most
$2^{2t-3h/4}$. This follows by testing
$z+\sum_i a_i y_i=\sum_i b_i x_i$ for each $a,b$.
Since $h\ge m/3$ and $\rho'\le\rho(D)$, we have
$t\le3073T$, so $2t<3h/4$. Choose a tuple with $z\notin W$.
Use a basis of $W$ followed by $z$. Two points of $D'$ agreeing
on $W$ agree on $z$ by \eqref{eq:graph}. This excludes the
desired value on their sum. Lifting by $J$ preserves all pairings
and gives the promised distance and $k\le2t+1\le6147T$.
\end{proof}

\paragraph{Order of the query bound.}
Even without the distance condition one sometimes needs order $T$
queries. For $4\le L\le\log m$ take $\lfloor Lm\rfloor$ independent
uniform points and adjoin zero. If a fixed surjective $k$-bit map
misses a nonzero value $\lambda$ on pair sums, the images of the
sample lie in a transversal of the pairs $\{a,a+\lambda\}$.
There are $2^{2^{k-1}}$ transversals, each containing half the
range. The probability that any such map with $k\le L/2$ exists
is bounded by
\[
        \sum_{1\le k\le L/2}
                 2^{km+k+2^{k-1}-\lfloor Lm\rfloor}=o(1).
\]
Thus some sets with $T\le1+L$ require more than $L/2$ queries.
The theorem then implies $T=\Theta(L)$ on these examples.
This concerns the query count alone.

\section{A structured exponential lower bound}
\label{sec:application}
For a set $D$ of binary labels let $\rho(D)$ be as in
Theorem~\ref{thm:dict-hash}. It is at most $|D|$ and cannot
increase under a linear map $L$, by $M\mapsto LML^{\mathsf T}$.
Write $\mathbb B_b$ for the Hamming ball of radius $b$ about
zero in the indicated physical coordinates.

\begin{thm}[Cover and escape bounds]
\label{thm:cover}
For circuits \eqref{eq:main}, fix $d$, a balance parameter $0<\gamma<1/2$ and a nonnegative integer
$e$. Choose an input $i$ and a cut $X,Y$ of the remaining bits,
with $|X|,|Y|\ge\gamma n$. Suppose $U\le\F_2^X$ has dimension
at most $\delta n$ and $0\in D\subseteq\F_2^X$, where
\[
        T=1+\rho(D)/n\le \delta\log n,\qquad
        \mathcal B=U+D+D+\mathbb B_e .
\]
Here $\delta>0$ is sufficiently small in terms of $d,\gamma,e$.
Define the polynomial function
\[
       H_{ji}(t)=(-1)^{u_{j,i}}G_j(t+v_{j,i})-G_j(t)
                    \quad(t\in\F_3),
\]
using \eqref{eq:table}. Call a table active at $i$ if its
difference between $i=1$ and $i=0$ modulo three is nonzero
as a function of the other bits and $H_{ji}\not\equiv0$.
Put $J=\{j:\text{table }j\text{ is active at }i,\ u_j|_X\notin\mathcal B\}$.
There are constants $c,C>0$ depending only on $d,\gamma,e$, with $C\delta<1/2$,
such that for all sufficiently large $n$ the following hold.
\begin{enumerate}
\item If $J$ is empty then $\log(2+s)\ge c n\,2^{-CT}$.
\item For any fixed $K>0$, if $s\le n^K$, then
$|J|\ge c_K n^2\,2^{-CT}/\log^2 n$. The constant $c_K>0$
and the threshold may also depend on $K$. One can further
require $u_j|_Y$ to be outside any one specified binary subspace
of dimension at most $\delta n$.
\end{enumerate}
\end{thm}

For example, even if the elements of $D$ are fully dense in
the physical coordinates, $|D|=O(n)$ gives an exponential gate
bound under complete coverage. A set of size $o(n\log n)$
gives $\log(2+s)\ge n^{1-o(1)}$ under complete coverage.
This hypothesis is substantive. The proof allows a fixed
number of errors in the physical coordinates in addition to
the two arbitrary labels.

\begin{proof}
Reserve a fixed fraction of $X$ and split the rest into
$e+3$ disjoint pools of linear size. On a pool $I$ choose
a basis map $J_I:\F_2^{m_I}\to (U|_I)^\perp$ with an identity
submatrix on $m_I$ positions. Such a map follows by Gaussian
elimination and $m_I=\Omega_{\gamma,e}(n)$. Apply
Theorem~\ref{thm:dict-hash} to $J_I^{\mathsf T}(D|_I)$.
Its parameter is $O_{\gamma,e}(T)$, hence at most $m_I/65536$
for sufficiently large $n$. Lift the resulting
vectors by $J_I$, then extend by zero outside $I$. Their
weights do not decrease, and the lifted vectors annihilate
$U$. Thus all pair sums in $U+D+D$ miss the indicated
binary value on this pool. Use all these tests on all pools,
writing $p_1,\ldots,p_k$ for the resulting independent
vectors and $\lambda$ for the concatenation of the missing
values. We have
\[
 k\le K_0 T,\qquad
 \Big|\sum_j \sigma_jp_j\Big|\ge c_0 n
               \quad(0\ne\sigma\in\F_2^k).
\]
Here $K_0,c_0>0$ depend only on $\gamma,e$, since the
pool sizes and their kernel dimensions are bounded below by
fixed fractions of $n$ once $\delta$ is small enough.
No member of $\mathcal B+\mathbb B_2$ has test value $\lambda$,
since at most $e+2$ errors leave at least one pool intact.

Let $v_\sigma=\sum_j\sigma_j p_j$, $M=2^k$. Form the row
operation of Section~\ref{sec:filters} on these flips with
$c_\sigma=(-1)^{\lambda\cdot\sigma}$. On a physical Walsh
label $u$ it gives the multiplier
\[
   \sum_\sigma (-1)^{\lambda\cdot\sigma+u\cdot v_\sigma}
        =2^k[\, (u\cdot p_j)_j=\lambda\,]\quad\text{in }\F_3 .
\]
At fixed $y$ the difference of a table has the form
\[
   F_j(t+v_{j,i})-F_j(t)+
        (-1)^{u_j|_X\cdot x+u_j|_Y\cdot y} H_{ji}(t),
       \qquad t=v_j|_X\cdot x+v_j|_Y\cdot y .
\]
Each polynomial in $t$ has degree at most two. Replacing bits
by $(1-(-1)^{x_r})/2$ shows that the first part has Walsh
support in $\mathbb B_2$ and the second in $u_j|_X+\mathbb B_2$.
As $0\in\mathcal B$, the row operation kills every unmodulated
part. It kills all remaining terms outside $J$ as well, including
the case of a difference that vanishes as a whole.

Group physical positions outside the reserve according to
their membership in the $k$ basis flips. There are at most
$M$ groups. Let $b_0$ be the integer part of the minimum
nonzero combination weight divided by $2M$, capped at the
reserve size. Ignoring groups smaller than $b_0$ leaves the
$M$ patterns distinct since the discarded positions total
less than the minimum distance. Consequently $b_0\ge c_1 n/M$ for a fixed $c_1>0$ once
$M\le n^{1/4}$ and $n$ is large. To arrange this take
$\delta\le1/(8K_0)$ in addition to the dimension constraints.
Thus $b_0/M\ge c_1\sqrt n$ uniformly, including rounding.

For polynomial $s$, Lemma~\ref{lem:filter} gives a rank of
at least $c'_K n^2/(M^3\log^2 n)$.
The column operation of Corollary~\ref{cor:twosides} removes
labels in the specified column subspace. Each remaining table
still contributes at most rank six. This proves the second claim with $C=3K_0$ (enlarging $K_0$ initially if necessary).

For the first claim, argue by contradiction with
$\log(2+s)<c n2^{-CT}$, for this $C$ and $c$
sufficiently small. The normalization proof applies because
$\log(2+s)+\log n$ is a sufficiently small fraction of $n$.
The lists satisfy $A+E=O(\log(2+s)+\log n)$, so
$M(A+E)\le c'_d b_0$ for as small a constant as needed, by decreasing $c$ and increasing the threshold. Indeed $n2^{-CT}\le n/M^2$ and
$\log n=o(b_0/M)$ uniformly. Only nonvanishing is needed.
Use Lemma~\ref{lem:flips} on the row blocks with the column
assignment fixed, including the two control slots for each
flip. Their offsets differ by one. We can set the squares to
a singleton anywhere among these $2M$ readings. The row
operation applied to $P_1-P_0$ is then nonzero, contrary to
the disappearance of all tables when $J$ is empty.
\end{proof}

\paragraph{A single sign spectrum.}
Let $V$ be a cube-root list for $a$ and $S$ the Walsh support
of $1+h$ over $\F_3$, where $a\oplus h=R(|x|\bmod d)$.
If $S$ projects into $U+D+D+\mathbb B_e$ on the row side of a
balanced cut, with the same bounds on $\dim U$ and $T$, then
$\log(2+|V|+|S|)\ge c n2^{-CT}$. Indeed, set $P=h=(1+h)-1$
and use one slot per flip without a control. The filter kills
the constant and all projected labels. Under the contrary size
assumption Lemma~\ref{lem:flips} again gives a singleton.
\subsection{Comparing the covering assumptions}\label{sec:comparison}

Theorem~5 of \cite{R8} for $d=5$ uses $g=o(\log^2 n)$ groups.
Each group permits a subspace of dimension $r$ on a set of at
least $n/4$ coordinates, with radius $e'$ such that
$(r+1)(e'+1)\le n^{1-\beta}$ for fixed $\beta>0$. Different
groups may use different coordinates. The following examples
separate this condition and ours on binary label families. They
make no claim about correctness of any circuit.

\paragraph{Pair sums of dense labels.}
Choose a control $i$, put a one there in every row, and on
the other $n-1$ coordinates use all pair sums from zero and
$n$ independent uniform binary vectors. These rows can all
be active at $i$ by taking the table $T(t)=(-1)^t$ and using
the binary entries themselves as weights. On any $X$ disjoint
from $i$ the projections meet our condition with $U=0$, $e=0$
and $\rho(D)\le n$.

With probability tending to one no comparison cover exists,
even allowing $g\le\log^2 n$ and $r,e'\le n/\log^4 n$ in each
group. These bounds subsume the preceding restrictions for any
fixed $\beta$ and large $n$. The number of such systems of
coordinate sets, bases and radii is at most
$2^{O(g(n+n^2/\log^4 n+\log n))}=2^{o(n^2)}$, also after
summing over $g$. For a fixed system, each of the $n$ sampled
rows (sums with zero) has probability at most
\[
    g\,2^{1+n/\log^4 n-n/4}
              \sum_{j\le n/\log^4 n}\binom nj
     \le 2^{-n/4+o(n)}
\]
of being covered. Independence and a union bound prove the claim.

\paragraph{A growing Hamming radius.}
Conversely take all rows of weight at most $\lfloor n^{3/4}\rfloor$
on $n$ bits, using the same parity tables. They satisfy the old
condition with one group, zero subspace and, for example,
$\beta=1/5$. At any control $i$, all rows with a one there
are active. Their projections onto any balanced side $X$ include
the ball of radius $r=\lfloor n^{3/4}\rfloor-1$.
Modulo a subspace $U$ of dimension at most $\delta n$, $\delta<\gamma/2$,
there are still $\Omega(n)$ independent coordinate images.
The ball therefore has at least $2^{\Omega(n^{3/4}\log n)}$
distinct images by summing distinct $r$-subsets of these images.

If $\rho(D)=O(n\log n)$, the largest coordinate set on which
$D$ realizes every pattern has size $b=O(\sqrt{n\log n})$.
Indeed, projection onto $b$ such coordinates gives every symmetric
matrix in the span of outer products, by using singleton and
two-element supports, so $b(b+1)/2\le\rho(D)$. The
Sauer--Shelah bound \cite{Sauer,Shelah} gives
$|D|\le\sum_{j\le b}\binom{|X|}j=2^{O(\sqrt n\log^{3/2}n)}$.
For completeness, projecting away the last coordinate gives
one family of realized prefixes and a second family of prefixes
admitting both extensions. Their sizes sum to the original size,
and their maximum shattered sizes are at most $b,b-1$, respectively.
Induction and Pascal's identity give the bound, with the empty
family used for a negative parameter.
Thus $D+D+\mathbb B_e$ for fixed $e$ has at most
$|D|^2 n^{O_e(1)}$ images, too few for the ball.

\section{An explicit bound checked in Lean}\label{sec:lean}
This section specializes to $R(t)=[t=0]$ modulo five. We give
the finite constants and a proof using integer weights and
Eisenstein integers. It takes the same route through a marked
difference, but avoids a general theory of valued fields.

\begin{thm}[Finite gate and wire bounds for the zero class modulo five]
\label{thm:finite}
For every $n\ge0$ set $b=1+\lfloor\log_2 n\rfloor$ when $n>0$
and $b=1$ at zero. Write $W=\sum_j|\supp w_j|$.
Every circuit \eqref{eq:main} for $[|x|\equiv0\bmod5]$, with
arbitrary top accepting set, satisfies
\[
          n^2\le5(32768b)^2s,\qquad n^3\le5(32768b)^2W .
\]
\end{thm}

\noindent The following steps prove Theorem~\ref{thm:finite}.
Throughout the rank argument $m,l$ denote the sizes of the two
sides after removing a control.

\paragraph{A finite transfer test.}
For a list of length at most $M$ on $m$ bits use
\[
            \operatorname{Fits}(m,M)\quad\Longleftrightarrow\quad
                           4M^2\,11^m<12^m .
\]
In either characteristic the original alphabet has size at most
three. If the list vanishes on one class modulo five, it equals
the negative sum of its four nontrivial fifth-root twists on the
whole cube, by the same geometric sum as in
Lemma~\ref{lem:transfer}. The two alphabets are disjoint, each
of size at most twelve. In any coordinate take the most frequent
label of each expansion. At least one of the two corresponding
contractions preserves nonvanishing. Otherwise a nonzero function
would factor by two different labels in the same coordinate.
The product of the two lengths decreases by a factor at most
$11/12$ at each step. On exhausting the coordinates a nonzero
function needs at least one term in each list, contrary to the
test. This proves the needed transfer.

\paragraph{The rank parameters.}
Put
\[
 B_j=1+3s(2j+1),\quad S_j=1+2s(j+1)^2,\quad
 L_j=2(S_j^2+1)^2S_j .
\]
On $j$ free coordinates, the expansions in
Section~\ref{sec:gates} have lengths at most $B_j,S_j$
respectively. In the first count each linear multiplier uses
one constant and two terms per bit. In the second there are two
parity choices and products of two labels chosen from the
constant and the $j$ singleton labels. We claim that the rank of
$P_1-P_0$ after normalization is at least $qt$ when $q,t\ge1$
and all three tests below hold.
\begin{align}
 &\operatorname{Fits}\big(m,(B_m+1)^{2(3t+1)}\big),\qquad
   \operatorname{Fits}\big(m,(S_m^2+1)^2\big),\label{eq:fitsr}\\
 &\operatorname{Fits}\big(l,(L_l+1)^{2(q+1)}\big).\label{eq:fitsc}
\end{align}
The row budgets suffice for normalization on the full input. One may fix all other positions to their values at an attained
point and vary just the row bits. A test of either output
component can be held while changing the weight to any class.
Thus the literal argument of Section~\ref{sec:gates} applies.
The change of the binary constant and the ternary offset can
also be implemented by one translation modulo six.

With a reference column of weight four modulo five, make the
two reference squares zero at a row of weight one modulo five.
This uses just the second test for holding the squares and the
first for holding the two binary readings. The translates of the
profile on the two slots include $00,10,01$, whose pairwise XORs
give all changes. The column test \eqref{eq:fitsc} guarantees the
existence of the reference by transfer of the constant function.
Mark the columns with two zero squares at this row. Holding
both binary readings on the reference and up to $3t$ marked
competitors of weight zero costs the first test in
\eqref{eq:fitsr}. Moving to row weight two then isolates the
reference as in Section~\ref{sec:rankproof}. Thus even the span
of any $3t$ competitors misses the marked reference column.

\paragraph{Simultaneous interpolation over the integers.}
Compress to $r$ independent rows of the marked matrix, with
column vectors $B(y)$ and reference $b_*=B(y_*)$. The row
functions are linear combinations modulo three of at most $L_l$
common Boolean features of the form $(1\pm\chi(y))/2$ for Walsh
characters $\chi$. Indeed, each of the two marker factors has
at most $S_l^2+1$ labels. The difference has at most $S_l$
common labels, since its two slices use the same projected set.
Include both polarities for each product label.

Products of at most $2(q+1)$ features use at most
$(L_l+1)^{2(q+1)}$ common Walsh labels by padding with the
constant. Distinct Walsh characters are independent modulo
three on the cube by orthogonality, and remain so on the
competitor weight class by \eqref{eq:fitsc}. Hence a square
minor of their evaluation matrix is invertible modulo three.
We can reproduce evaluation at $y_*$ on all these characters
with a single vector of integer weights supported on competitors,
modulo $3^{q+1}$. Indeed, solve modulo three and correct each
successive digit with the same minor applied to the current
residual divided by the previous power of three. The same weights
reproduce the feature products since two is a unit modulo $3^{q+1}$.

Let $\zeta$ be a primitive cube root in the Eisenstein integers.
For $\theta\in\F_3^r$, the phase $\zeta^{\theta\cdot B(y)}$ is a
product of factors $1+(\zeta^c-1)\phi(y)$ over features $\phi$
with coefficients $c\in\F_3$. Terms of degree at least $2(q+1)$
are divisible by $3^{q+1}$ since $(\zeta-1)^2=-3\zeta$.
Writing $w_y$ for the common weights, we obtain
\[
         u_\theta=\sum_y w_y\zeta^{\theta\cdot(B(y)-b_*)}
                           \equiv1\pmod{3^{q+1}} .
\]

\paragraph{A moment argument without denominators.}
For $0\le j<t$, the identity $\sum_\theta u_\theta^{3j+1}=0$
follows by the same orthogonality and short-sum exclusion as in
Lemma~\ref{lem:adic}. Set $u_\theta=1+3y_\theta$ and
$H(Y)=Y+3Y^2+3Y^3$. Both $y_\theta$ and $H(y_\theta)$ are
multiples of $3^q$. Since $9H(y_\theta)=u_\theta^3-1$,
binomial expansion and cancellation of $9^j$ give
$\sum_\theta u_\theta H(y_\theta)^j=0$ for $j<t$.

Here is a short way to finish. The polynomials
$(1+3Y)H(Y)^j$, $0\le j<t$, form a unitriangular basis modulo
$Y^t$ over $\Z$. Express $1$ in that basis modulo $Y^t$,
evaluate at the $y_\theta$ and sum. It follows that
$3^{qt}\mid\sum_\theta1=3^r$, whence $r\ge qt$ as three is
a nonunit. The formal proof implements this triangular step
by an equivalent recurrence. For
$S_{a,j}=\sum_\theta u_\theta y_\theta^a H(y_\theta)^j$
use
\[
 S_{a+1,j}=S_{a,j+1}-3S_{a+2,j}-3S_{a+3,j}.
\]
Divisibility starts at $a+j\ge t$ and proceeds by descending
total degree, then ascending $a$ at fixed degree using the zero
moments. Finally descend in $a$ from $a=t$ using
$S_{a,0}=\sum_\theta y_\theta^a+3\sum_\theta y_\theta^{a+1}$.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
For $0<n<2^{19}$ each input is essential by comparing the zero
input and a singleton. Hence $s\ge1$, $W\ge n$ and
$n\le32768b$ (separate $n\le32768$ and $b\ge16$).
At zero both inequalities are immediate. For larger $n$, prune
zero rows as in Section~\ref{sec:gates}. More than $n^3$ surviving
rows already suffice for both inequalities, so assume $s\le n^3$
after pruning. Take
\[
        t=q=\left\lfloor n/(16384b)\right\rfloor .
\]
We have $16384b\le n$ at $2^{19}$ and thereafter by doubling at
successive powers of two. A nearly even cut gives both sides
at least $\lfloor n/4\rfloor\ge2048b(t+1)$.

For $j\le n$, $B_j+1,S_j\le2^{9b}$ and $L_j+1\le2^{50b}$
by substitution using $s\le n^3$ and $n\le2^b$.
For a length at most $2^r$, $8(2r+3)$ bits suffice for the
transfer test since $2\cdot11^8\le12^8$.
The three exponents $r$ needed in \eqref{eq:fitsr} and
\eqref{eq:fitsc} are at most $18b(3t+1)$, $2(18b+1)$ and
$100b(t+1)$ respectively. Thus all three tests hold.
Each input has at least $t^2/5$ incident gates by the orbit
bound. Summing gives $5W\ge nt^2$, and $5s\ge t^2$.
Since $t\ge n/(32768b)$ this proves both claims.
\end{proof}

\paragraph{Scope of verification.}
The companion project uses Lean 4.19.0 \cite{lean} and Mathlib v4.19.0 \cite{mathlib}.
The public statements \texttt{ModSix.mod5\_lower\_bound} and
\texttt{ModSix.interval\_lower\_bound} use lists of weight vectors
and six-entry tables with values in $\Z_6$. Reducing integer
tables modulo six preserves the output. The second statement
specializes to the accepting interval $\{0,1,2\}$. The only
mathematical premise in either statement is correctness on every
Boolean input. The project checks the finite inequalities above
and a full-cube ternary difference estimate with explicit size
conditions. Two additional modules check the six- and seven-control
layer identities in Theorem~\ref{thm:odd} and the first inequality
of Lemma~\ref{lem:diag-eval} for symmetric bilinear forms.
The arbitrary-profile and mixed-fiber theorems,
the binary cut-rank argument, the probability estimate in Lemma~\ref{lem:diag-eval},
Theorems~\ref{thm:dict-hash} and~\ref{thm:cover}, and the appendix
are outside the formalization. The supplied scripts report
axiom dependencies and replay the safe project declarations
using the Lean kernel with its external libraries trusted.

\section{What remains open}
Theorem~\ref{thm:main} removes a factor of $\log^2 n$ from
the denominators in the gate and wire bounds of \cite{R8}.
Theorem~\ref{thm:cover} gives an exponential bound under a
hypothesis on the binary rows. We have no proof that an
arbitrary small circuit satisfies that hypothesis.

The product of the two parameters in Lemma~\ref{lem:adic}
is natural for the abstract interpolation problem. For
$1\le L<r$ let $b=\mathbf1\in\F_p^r$ and let $A$ consist of all
indicators of sets of size at most $L$. With
$k=\lfloor(r-1)/L\rfloor$, the union of the supports of any $k$ summands misses a coordinate, so all the required exclusions hold. For any function
$f$ on the Boolean cube, truncate its multilinear expansion
at degree $L$ and evaluate at $\mathbf1$. This is a fixed
integer combination of values on $A$ by Boolean inclusion-exclusion.
On $f(x)=\zeta^{\theta\cdot x}$ the omitted terms all have
valuation at least $L+1$, since
\[
            f(x)=\prod_i(1+(\zeta^{\theta_i}-1)x_i).
\]
Thus the same set has precision $q=L+1$. With, for example,
$L=\lfloor\sqrt r\rfloor$, both parameters grow and $kq$
has order $r$. A superpolynomial conclusion cannot follow just
by increasing the dimensional lower bound to a superpolynomial
function of these two parameters in this generality.
The example makes no assertion about the modular XOR problem. It only tests the abstract lemma.

\appendix
\section{Common differences and the cost of a corner identity}
\label{sec:corner14}

Use a pure cube-root list $V$ for $a$ and actual Walsh support $S$
for $H=1+h$ over $\F_3$, with $a\oplus h=R(|x|\bmod d)$ as above.
Set
\[
 q=\lceil\log_{3/2}(2+|V|)\rceil,\quad
 m=3\cdot 2^{\lceil\log_2 q\rceil},\quad
 D=\log_2(2+|S|).
\]
Assume $m\le n$. Choose any $m$ positions $G$ with any connected graph on them.
Write $z$ for the corresponding bits and $y$ for the $b=n-m$
remaining bits. For each edge transposition $\tau$ and assignment
$z$, record the bit
\[
 Q_{\tau,z}(y)=a(z,y)\oplus a(\tau z,y)
             =h(z,y)\oplus h(\tau z,y).
\]
Denote the whole word by $Q(y)$ and put
$L(y)=a(\mathbf0,y)\oplus a(\mathbf1,y)$.

\begin{thm}[A parity hard to determine on the attainable words]
\label{thm:corner14}
There is a fixed binary vector $\lambda$ with $L(y)=\lambda\cdot Q(y)$.
Let $B$ be the nonempty support of a ternary sign list on $y$ of
log length at most $c_db$, and put $k=\lfloor c_db/D\rfloor\ge1$,
where $c_d$ is sufficiently small. Here the support means the set of inputs on which the sum is
nonzero. On $B$, the nonzero set of
any ternary polynomial in $Q$ of degree at most $k$, if nonempty,
contains both values of $L$. In particular both consequences below hold even on $B$.
\begin{enumerate}
\item Every such parity expression for $L$ needs more than $k$ entries.
\item Some $k$ entries of $Q$, together with $L$, attain all
$2^{k+1}$ binary patterns.
\end{enumerate}
\end{thm}
\begin{proof}
On the binary span of $a(\cdot,y)$ all functions have the same
available character labels on $G$. The kernel of the swap map consists of symmetric functions,
since the edge swaps of a connected graph generate every permutation. Every such function has equal
values on the two corners by a short recurrence. Indeed, on successive coordinates contract the
one-slice minus a most frequent cube root times the zero-slice.
Each contraction removes at least a third of the terms. On a
symmetric weight sequence this is a forward shift minus the root.
After $q$ steps the list vanishes since $(2/3)^q|V|<1$
(pad with arbitrary factors if the list vanishes early), and the product of the $q$
linear factors divides $X^m-1=(X^3-1)^{m/3}$ in characteristic two.
The recurrence holds at each starting weight through $m-q$,
so multiplication by the cofactor of degree $m-q$ gives
equality of the two corner values. The corner difference thus vanishes on the kernel and factors
linearly through the swap map.

Every $Q_{\tau,z}$ equals $H(z,y)H(\tau z,y)-1$ over $\F_3$.
All its Walsh labels belong to the same set of pair sums of
projections of $S$, with zero adjoined. Thus the polynomial
has log length at most $2kD$, regardless of its number of monomials.
At a point of its nonzero set in $B$, also prescribe the two values
$h(\mathbf0,y),h(\mathbf1,y)$. Multiply their indicator tests,
the polynomial, and the list defining $B$. The log length is at most
$c_db+2(k+1)D$. Weight transfer gives every residue of $|y|$.
Now $L$ varies because $R(j)\oplus R(j+m)$ is nonconstant.
$m$ is coprime to the odd modulus $d$, and a flip on every step
is impossible on an odd cycle.

A fixed pattern on at most $k$ entries has a degree-at-most-$k$
indicator. This proves the first assertion. To see the second,
consider squarefree monomials on the attained $Q$ words in $B$.
They span all ternary functions there by point indicators.
Some monomial of degree greater than $k$ must be independent of
all lower degrees, since $L$ is determined by the word and a
point indicator cannot have degree at most $k$.
Its variable set realizes every pattern, since a missing pattern
would give a vanishing product of literals expressing that
monomial by lower degrees. Retain $k$ of these entries and use
the first part of the proof for each pattern.
\end{proof}

In particular, if both lists have polynomial size, no nonempty
leaf reporting $L$ exactly can have mixed linear query rank
$o(n)$, even for adaptive queries. Along that path, basis equations
for the parity and ternary forms define a nonempty fiber. Repeat
the preceding transfer for the two corner bits directly on this
fiber by Lemma~\ref{lem:transfer}. Its exact characteristic-zero
indicator has length at most $3^{o(n)}$, so both values of $L$
still occur. This also applies to reporting
the entire word, without asserting the same for an individual bit.

\begin{prop}[A limitation of identities imposed separately on each label]
\label{prop:corner14}
Let $2\le t\le n$. For $s\ge Cnt\log_2(2t)$ independent uniform
labels $v\in\F_3^n$, except with probability $\exp(-\Omega(n))$,
there is no nonzero polynomial $P(Z)=\sum_{x\in T} c_x Z^x$
over $\F_4$ with $T\subseteq\{0,1\}^n$ and $|T|\le t$ vanishing at
all the vectors $(\omega^{v_i})_{i=1}^n$.
\end{prop}
\begin{proof}
Write $f(v)=P(\omega^v)$ and let $\delta$ be its nonzero fraction.
Take $T$ to be the actual support, of ternary linear rank $r$.
The matrix $(f(u+v))_{u,v\in\F_3^n}$ has rank $|T|$ over
$\F_4$ by character independence. Its uniform random row has
entropy $r\log_2 3$. Two rows coincide precisely when their
indices differ by a vector orthogonal to $T$. Choose $|T|$
independent columns. They determine the row, and each is nonzero
with probability $\delta$. By entropy subadditivity,
\[
 r\log_2 3\le t\big(H_2(\delta)+\delta\log_2 3\big)
              \le O(t\delta\log_2(2t)).
\]
Indeed $\delta\ge 1/t$, since every row is nonzero on at least
one basis column. A constant nonzero polynomial cannot vanish.
For $r\ge1$ the number of candidates is at most
$3^{nr}(1+3^{r+1})^t$, choosing a spanning basis, then terms
and coefficients with padding. Each fails to be detected with
probability at most $\exp(-s\delta)$. Sum over $r$.
\end{proof}

A corner identity using $l$ swaps on every individual cube-root
term gives just such a test with at most $2l+2$ monomials, by
listing the corners and the endpoints of the swaps. It is
nonzero because the two distinct corner weights cannot cancel
against equal-weight pairs. The same observation applies after
repeating physical bits or using literals, provided the resulting
physical pairs have equal weights and the corners differ in weight.
This obstruction concerns a method for constructing short
identities on arbitrary label lists. It makes no claim that a
random list can occur in a solution.
\begin{cor}[One common difference on a fixed cut]\label{cor:corner14rank}
Assume $|V|,|S|\le n^K$. Fix a balanced cut $U,Y$ and
$i\in U$. For all but at most $m-2$ possible $j\in U\setminus\{i\}$,
the common Boolean difference
\[
 q_{ij}=a|_{x_i=1,x_j=0}\oplus a|_{x_i=0,x_j=1}
       =h|_{x_i=1,x_j=0}\oplus h|_{x_i=0,x_j=1}
\]
satisfies
\[
 \rank_{\F_2}q_{ij}[U\setminus\{i,j\},Y]
          =\Omega_{d,K}(n^2/\log^3 n).
\]
Here the exceptional partners may depend on the cut.
\end{cor}
\begin{proof}
Take any $G\subseteq U$ of size $m$ containing $i$, using
the star centered there. The corner difference $L$ and the bit
$h(\mathbf0,\cdot)\oplus h(\mathbf1,\cdot)$ on the remaining
variables form a solution with lengths at most $2|V|, |S|^2$
and nonconstant profile $R(s)\oplus R(s+m)$. Indeed the
second bit equals $H(\mathbf0,\cdot)H(\mathbf1,\cdot)-1$
in $\F_3$ and is its own square root. The projected pair sums
of the nonempty $S$ already include zero.
The binary rank bound applied on $U\setminus G,Y$ gives
$\rank_{\F_2}L=\Omega_{d,K}(n^2/\log^2 n)$.
For a fixed $j$ every row used in the parity expression for $L$
from the edge $\{i,j\}$ is either zero or a row of the same
matrix $q_{ij}[U\setminus\{i,j\},Y]$. Hence
\[
       \rank_{\F_2}L\le
       \sum_{j\in G\setminus\{i\}}\rank_{\F_2}
               q_{ij}[U\setminus\{i,j\},Y].
\]
Choose the $m-1$ partners of smallest rank and use $m=O_K(\log n)$.
\end{proof}
\section*{Data, source and use of AI}
The companion archive associated with
\href{https://doi.org/10.5281/zenodo.25746665}{10.5281/zenodo.25746665}
contains the manuscript source, the Lean project, its verification
logs and finite checks. No experimental assumption is used in
the proofs. OpenAI ChatGPT and Codex were used extensively for
proof development, drafting, literature searches, writing and
testing the formalization, and checking the arguments. The scope
of kernel verification is specified in Section~\ref{sec:lean}.

\end{document}